\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Eight conjectures on Birnbaum importances in linear consecutive-k-out-of-n systems}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}

\newcommand{\file}[1]{\texttt{#1}}

\title[Birnbaum importances in consecutive-$k$-out-of-$n$ systems]{Eight conjectures on Birnbaum importances in linear
consecutive-$k$-out-of-$n$ systems}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A linear consecutive-$k$-out-of-$n$ system is a row of $n$ components that fails if $k$ consecutive components fail.
The Birnbaum importance of a component is the derivative of the reliability of the system with respect to the
reliability of the component, and the order of the importances tells where good components should stand. For
components of equal reliability $p$, Chang, Chen and Hwang (2002) and Zhu, Yao and Kuo (2012) stated eight conjectures
on this order. We prove seven of them. For every $p$, component $k+1$ is less important than all components between
$k+1$ and $n-k$, component $2k+1$ is less important than all components between $2k+1$ and $n-2k$, and component $3k+1$
is less important than component $3k+2$. Two orders conjectured for $p=1/2$ are true, one of them for all $p\ge1/2$ and
the other one for all $p\le1/2$. The eighth conjecture says that for $p=1/2$ and $t\ge2$ component $tk+1$ is less
important than every later component of the first half. This is true for all $k$ if $t\le8$ and false for some $k$ if
$t\ge9$. The smallest counterexample has $k=3$ and $n=65$. For every $k\ge3$ and every $p$ the order fails for infinitely
many $t$, because the importances follow a wave whose period is not $k$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The system and the importance of its components}

A \emph{linear consecutive-$k$-out-of-$n$ system} is a row of $n$ components that fails if and only if at least $k$
consecutive components fail. An example is an oil pipeline with $n$ pump stations, where every station can send the oil
as far as the next $k$ stations. We assume that the components work independently of each other, each with the same
probability $p$, where $0<p<1$, and we write $q=1-p$.

The \emph{Birnbaum importance} \cite{Birnbaum} of component $i$ is
\[
  I_n(i)=P(\text{the system works}\mid\text{component $i$ works})-P(\text{the system works}\mid\text{component $i$ fails}).
\]
It also depends on $k$ and $p$, which the notation does not show. It is the derivative of the reliability of the system
with respect to the reliability of component $i$. So if the components have slightly different reliabilities
$p+\varepsilon_1,\dots,p+\varepsilon_n$, then the reliability of the system changes by about
$\sum_iI_n(i)\varepsilon_i$, and this sum is largest if the better components stand at the positions of larger
importance. What matters for the placement of components is therefore the order of the importances. Heuristics for the
component assignment problem are based on it, see \cite{LinKuo,YZK}.

A row can be read from both ends. So $I_n(i)=I_n(n+1-i)$, and it is enough to know the order in the first half of the
system, that is, for $i\le(n+1)/2$. For $k\le2$ and for $n\le2k$ this order is known completely
\cite[Section~2.1]{Yao}. From now on $k\ge3$.

\begin{table}[ht]
\centering
\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{l@{\quad}rrrrrrrrrrr}
\toprule
$i$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\
\midrule
$N_{i-1}$ & 1 & 2 & 4 & 7 & 13 & 24 & 44 & 81 & 149 & 274 & 504\\
$N_{21-i}$ & 223317 & 121415 & 66012 & 35890 & 19513 & 10609 & 5768 & 3136 & 1705 & 927 & 504\\
product & 223317 & 242830 & 264048 & 251230 & 253669 & 254616 & 253792 & 254016 & 254045 & 253998 & 254016\\
\bottomrule
\end{tabular}
\caption{The first half of the system with $k=3$, $n=21$ and $p=\frac12$. The importances have the same order as the
products in the last row.}\label{tab:example}
\end{table}

Table~\ref{tab:example} shows an example. For $p=\frac12$ let $N_m$ be the number of words of length $m$ in the letters
$0$ and $1$ without $k$ consecutive zeros. We shall see in Section~\ref{sec:products} that
$I_n(i)=(2N_{i-1}N_{n-i}-N_n)/2^{n-1}$, so the importances have the same order as the integers $N_{i-1}N_{n-i}$. For
$k=3$ the numbers $N_0,N_1,N_2,\dots$ are $1,2,4,7,13,24,44,\dots$, and from $7$ on each of them is the sum of the three
before it. In the example the importance grows up to component $k=3$, falls at component $4$, grows again up to
component $6$, falls at component $7$, and so on, with smaller and smaller differences.

\subsection{The conjectures}

Lin, Kuo and Hwang \cite{LKH}, Chang, Chen and Hwang \cite{CCH} and Zhu, Yao and Kuo \cite{ZYK} studied which parts of this
pattern are true in general. Table~\ref{tab:conj} lists eight orders that they left as conjectures. The numbers (2.32) to
(2.39) are not equations of this paper. They are the numbers in the thesis of Yao \cite[Section~2.3.2]{Yao}, whose second
chapter is the article \cite{ZYK}. All components in the table belong to the first half of the system, and \emph{all} $p$
means every $p$ with $0<p<1$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{llcll}
\toprule
 & conjectured order & $p$ & source & result\\
\midrule
(2.32) & $I_n(2k-1)>I_n(2k+1)$ for $k\ge4$ & $\frac12$ & \cite[Conjecture 3]{CCH} & true, Theorem~\ref{thm:half}(a)\\
(2.33) & $I_n(i+1)>I_n(i)$ for $2k<i<3k-1$ & $\frac12$ & \cite[Conjecture 2]{CCH} & true, Theorem~\ref{thm:half}(b)\\
(2.34) & $I_n(i)>I_n(tk+1)$ for $i>tk+1$, $t\ge2$ & $\frac12$ & \cite[Conjecture 1]{CCH} & false, Theorem~\ref{thm:t}\\
(2.35) & $I_n(i)>I_n(2k+1)$ for $i>2k+1$ & all & \cite[Section 5]{CCH} & true, Theorem~\ref{thm:all}(b)\\
(2.36) & $I_n(i)>I_n(k+1)$ for $i>k+1$ & all & \cite[Section 5]{CCH} & true, Theorem~\ref{thm:all}(a)\\
(2.37) & $I_n(2k+2)>I_n(2k+1)$ & all & \cite{ZYK} & true, case of (2.35)\\
(2.38) & $I_n(2k+1)>I_n(k+1)$ & all & \cite[Section 5]{CCH} & true, case of (2.36)\\
(2.39) & $I_n(3k+2)>I_n(3k+1)$ & all & \cite{ZYK} & true, Theorem~\ref{thm:all}(c)\\
\bottomrule
\end{tabular}
\caption{The eight conjectures.}\label{tab:conj}
\end{table}

\subsection{What was known}

For every $p$, component $1$ is the least important and component $k$ the most important one \cite{CCuH}. Some of the
orders in Table~\ref{tab:conj} had been claimed before they became conjectures. Lin, Kuo and Hwang
\cite[Proposition~5]{LKH} stated (2.33) and (2.35) for $p=\frac12$, but Chang, Chen and Hwang pointed out that the
proofs are incomplete \cite[Section~2]{CCH}. The orders (2.37) and (2.39) are cases of \cite[Theorem~2.8]{CCuH}, and this
part of the theorem was withdrawn in the corrigenda to that article.

Chang, Chen and Hwang proved (2.36), (2.37) and (2.38) for $p\ge\frac12$ \cite[Theorem~3.11, Corollary~3.12]{CCH}. For
$k=3$ they proved (2.35) to (2.39) for every $p$, and the order (2.34) with $t=3$ for $p\ge\frac12$
\cite[Section~4]{CCH}. In the limit $p\to0$ the leading terms of the importances satisfy $I_n(tk+1)\le I_n(i)$ for all
$t$ and all $i>tk+1$ in the first half \cite[Theorem~9]{CH}. For general $p$, however, the order (2.34) is false: if
$k=6$, $n=100$ and $p=0.2$, then component $7k+1$ is less important than component $6k+1$ \cite[Example~13]{CCH}.

\subsection{Results}

\begin{theorem}\label{thm:all}
Let $k\ge3$ and $0<p<1$.
\begin{enumerate}
\item[(a)] $I_n(i)>I_n(k+1)$ for all $n$ and $i$ with $k+1<i<n-k$.
\item[(b)] $I_n(i)>I_n(2k+1)$ for all $n$ and $i$ with $2k+1<i<n-2k$.
\item[(c)] $I_n(3k+2)>I_n(3k+1)$ for all $n\ge6k+3$.
\end{enumerate}
\end{theorem}

These are (2.36), (2.35) and (2.39), because for a component $i$ of the first half $i>k+1$ implies $i<n-k$, and $i>2k+1$
implies $i<n-2k$. The case $i=2k+1$ of (a) is (2.38), and the case $i=2k+2$ of (b) is (2.37).

Part (a) has a simple meaning for a designer. Since component $k$ is the most important one, we now have
$I_n(k+1)\le I_n(i)\le I_n(k)$ for $k\le i\le n+1-k$ and every $p$, as was expected in \cite[p.~30]{Yao}, and
$I_n(k)-I_n(k+1)\le q^k$ by \eqref{eq:band}. So, apart from the $k-1$ components at each end, all importances lie in an
interval of length at most $q^k$, with the components $k$ and $n+1-k$ at its upper end and $k+1$ and $n-k$ at its lower
end.

\begin{theorem}\label{thm:half}
Let $k\ge3$.
\begin{enumerate}
\item[(a)] There is a number $p_k$ with $0<p_k<\frac23$ such that $I_n(2k-1)>I_n(2k+1)$ holds for all $n\ge4k+1$ if and
only if $p<p_k$. We have $p_3<\frac12$, $p_k>\frac12$ for $k\ge4$, and $p_k\to\frac23$ for $k\to\infty$. For
$p\ge\frac23$ the order is reversed: $I_n(2k-1)<I_n(2k+1)$ for all $n\ge4k+1$.
\item[(b)] Let $\frac12\le p<1$. Then $I_n(i+1)>I_n(i)$ for $2k<i<3k-1$ and $n\ge2i+1$.
\end{enumerate}
\end{theorem}

So (2.32) holds for all $p\le\frac12$ if $k\ge4$, and (2.33) holds for all $p\ge\frac12$. That (2.32) can fail for larger
$p$ and (2.33) for smaller $p$ was known from examples \cite[Examples~14 and~15]{CCH}. The bound $\frac12$ in (b) is the
best possible one, see the end of Section~\ref{sec:half}. Together with the results of \cite{CCH},
Theorems~\ref{thm:all}(b) and~\ref{thm:half}(b) prove all statements of \cite[Proposition~5]{LKH}.

\begin{theorem}\label{thm:t}
\begin{enumerate}
\item[(a)] Let $p=\frac12$, $k\ge3$ and $2\le t\le8$. Then $I_n(i)>I_n(tk+1)$ for all $n$ and $i$ with $tk+1<i<n-tk$.
\item[(b)] Let $p=\frac12$. For every $t\ge9$ there are $k\ge3$, $n$ and $i$ with $tk+1<i\le(n+1)/2$ and
$I_n(i)<I_n(tk+1)$. The smallest $n$ for which this happens for some $t$ is $n=65$, with $k=3$, $t=10$ and $i=33$.
\item[(c)] Let $0<p<1$ and $k\ge3$. There are infinitely many $t$ such that for all sufficiently large $n$ there is an
$i$ with $tk+1<i\le(n+1)/2$ and $I_n(i)<I_n(tk+1)$.
\end{enumerate}
\end{theorem}

So conjecture (2.34) is false for every $k$, but the orders with $t\le8$ are true. In the smallest counterexample the
importances are
\begin{equation}\label{eq:counter}
  I_{65}(31)=\frac{42914248268147262}{2^{64}}\qquad\text{and}\qquad I_{65}(33)=\frac{42914248268139136}{2^{64}} .
\end{equation}
They agree in their first twelve digits. The conjectures had been tested for $p=\frac12$, $3\le k\le8$, $n\le50$ and
$n=60,70,\dots,200$ in \cite[Section~5]{CCH}, and for $p=0.01,0.02,\dots,0.99$, $3\le k\le20$ and $2k+1\le n\le10k+1$ in
\cite[Section~2.3]{Yao}. The system with $k=3$ and $n=65$ lies outside these ranges. The second range contains only orders
with $t\le4$, which are true. Some systems in the first range do violate the order, beginning with $n=80$, but there the two
importances differ by less than $2\cdot10^{-16}$, while the values printed in \cite{CCH} have at most $14$ decimals. For the
design of a system such differences do not matter. But the pattern of Table~\ref{tab:example} is not a general law, and
the proof of part (c) gives the reason: the deviations of the importances from their common value follow a damped wave,
and the period of this wave is not $k$.

For consecutive-$k$-out-of-$n$:G systems, which work if and only if at least $k$ consecutive components work, all results
hold with $p$ and $1-p$ exchanged \cite{KZZ,HCCL}.

\subsection{The idea of the proofs}

If component $i$ works, the system works if and only if the parts on the left and on the right of it work. So the order
of the importances is the order of the products $r_{i-1}r_{n-i}$, where $r_m$ is the reliability of a system with $m$
components. The numbers $r_m$ satisfy a linear recurrence with positive coefficients, and therefore an inequality between
such products holds for all $n$ as soon as it holds for a window of $k(k-1)/2$ pairs of indices (Lemma~\ref{lem:window}).
For Theorem~\ref{thm:all} even the corner of the window is enough (Lemma~\ref{lem:corner}): part (a) follows from
$r_{2k}^2>r_kr_{3k}$ and part (b) from $r_{3k}^2>r_{2k}r_{4k}$. In both cases the difference of the two sides is an explicit
power series in $p$ with positive coefficients (Lemma~\ref{lem:series}). For Theorem~\ref{thm:t} we compare $r_m$ with the
main term $Cx^m$ of its asymptotic expansion. A computer is used only for this theorem: for $3\le k\le19$ and $3\le t\le8$
part (a) is a list of $6834$ inequalities between integers, and part (b) needs one example for each $t$ from $9$ to $18$.

\section{Products of reliabilities}\label{sec:products}

\subsection{Two recurrences}

Let $r_m$ be the reliability of a system with $m$ components, so that $r_m=1$ for $0\le m<k$. A system with $m\ge k$
components works if and only if its first working component is one of the first $k$ components and the components
behind it form a working system. Hence
\begin{equation}\label{eq:first}
  r_m=\sum_{i=1}^kpq^{i-1}\,r_{m-i}\qquad(m\ge k).
\end{equation}
Throughout the paper we write
\[
  v=q^k,\qquad u=1-v,\qquad c=pv .
\]
Let $m\ge k+1$. The first $m-1$ components form a working system and all $m$ components do not, if and only if the last
$k$ components fail, the component before them works, and the first $m-k-1$ components form a working system. So
\begin{equation}\label{eq:two}
  r_k=u,\qquad r_m=r_{m-1}-c\,r_{m-k-1}\quad(m\ge k+1).
\end{equation}
Both recurrences are well known \cite{Hwang82,Shan}. For $p=\frac12$ we have $r_m=N_m/2^m$.

\begin{lemma}\label{lem:products}
\begin{enumerate}
\item[(a)] $I_n(i)=(r_{i-1}r_{n-i}-r_n)/q$ for $1\le i\le n$.
\item[(b)] $I_n(i+1)-I_n(i)=c\,\bigl(I_{n-k-1}(i)-I_{n-k-1}(i-k)\bigr)$ for $k<i<n-k$.
\end{enumerate}
\end{lemma}

Part (a) is due to Papastavridis \cite{Papa}. Part (b) is \cite[Lemma~4]{LKH} for $p=\frac12$ and a case of
\cite[Lemma~3.4]{CCH} for every $p$.

\begin{proof}
(a) If component $i$ works, the system works with probability $r_{i-1}r_{n-i}$. So
$r_n=p\,r_{i-1}r_{n-i}+qP$, where $P$ is the probability that the system works if component $i$ fails, and
$I_n(i)=r_{i-1}r_{n-i}-P=(r_{i-1}r_{n-i}-r_n)/q$.

(b) By \eqref{eq:two} we have $r_i=r_{i-1}-c\,r_{i-k-1}$ and $r_{n-i}=r_{n-i-1}-c\,r_{n-i-k-1}$. Hence
\[
  r_ir_{n-i-1}-r_{i-1}r_{n-i}=c\,\bigl(r_{i-1}r_{n-i-k-1}-r_{i-k-1}r_{n-i-1}\bigr).
\]
By (a) the left side is $q\,(I_n(i+1)-I_n(i))$. The two products on the right belong to the components $i$ and $i-k$ of
the system with $n-k-1$ components, so the right side is $cq\,(I_{n-k-1}(i)-I_{n-k-1}(i-k))$.
\end{proof}

By (a) we have $I_n(i)>I_n(j)$ if and only if $r_{i-1}r_{n-i}>r_{j-1}r_{n-j}$. For $n>2k$ it also gives, together with
\eqref{eq:two} and $r_{n-k-1}\le r_{n-2k-1}\le1$,
\begin{equation}\label{eq:band}
  I_n(k)-I_n(k+1)=\frac{r_{n-k}-u\,r_{n-k-1}}q=q^{k-1}\bigl(r_{n-k-1}-p\,r_{n-2k-1}\bigr)\le q^k .
\end{equation}

\subsection{A finite window}

For integers $K\ge k$, $a\ge0$ and $b\ge K$ let
\[
  D_K(a,b)=r_ar_b-r_Kr_{a+b-K}.
\]
By Lemma~\ref{lem:products}(a), $D_K(i-1,n-i)=q\,\bigl(I_n(i)-I_n(K+1)\bigr)$, and $i-1>K$ and $n-i>K$ mean that
$K+1<i<n-K$. We have $D_K(K,b)=0$, and $D_K(a,b)=D_K(b,a)$ if $a\ge K$. If $a\ge k$, we can apply \eqref{eq:first} to
$r_a$ and $r_{a+b-K}$ and \eqref{eq:two} to $r_{a+1}$ and $r_{a+1+b-K}$. This gives
\begin{align}
  D_K(a,b)&=\sum_{i=1}^kpq^{i-1}D_K(a-i,b)&&(a\ge k),\label{eq:Drec}\\
  D_K(a+1,b)-D_K(a,b)&=-c\,D_K(a-k,b)&&(a\ge k).\label{eq:Ddiff}
\end{align}

\begin{lemma}\label{lem:window}
Let $K\ge k$. If $D_K(a,b)>0$ for all $a,b$ with $K<a\le b<K+k$, then $D_K(a,b)>0$ for all $a,b>K$. In other words,
$I_n(i)>I_n(K+1)$ for all $n$ and all $i$ with $K+1<i<n-K$.
\end{lemma}

\begin{proof}
Let $b>K$ be fixed. For $a\ge K+k$ the first arguments on the right side of \eqref{eq:Drec} run from $a-k\ge K$ to
$a-1$. So at most one of the $k$ terms is $0$ because its first argument is $K$. If $D_K(a,b)>0$ for $K<a<K+k$, it follows
by induction that $D_K(a,b)>0$ for all $a>K$. We use this first for $K<b<K+k$. Then we know that $D_K(a,b)>0$ whenever
$a>K$ and $K<b<K+k$, and by symmetry we can use it for every $b>K$.
\end{proof}

The recurrence \eqref{eq:Drec} and the induction are those of \cite[Corollary~3.6]{CCH}. New is only that they are used for
both arguments, so that $k(k-1)/2$ inequalities decide the order for all $n$. If $D_K(a,b)\le0$ for some $a\ge K+k$ and
$b>K$, then \eqref{eq:Drec} shows that $D_K(a',b)\le0$ for some $a'$ with $K<a'<a$. So the smallest $n$ for which the order
fails belongs to a pair $(a,b)$ in the window, and $n=a+b+1\le2K+2k-1$. The same induction works for a function of one
variable: if $H(b)$ satisfies \eqref{eq:first}, and $k$ consecutive values are nonnegative and at most one of them is $0$,
then all later values are positive.

\subsection{The first values}

We write $\tbinom y2=\frac{y(y-1)}2$ and $\tbinom y3=\frac{y(y-1)(y-2)}6$. Let $A=r_{2k}$. Then
\begin{equation}\label{eq:values}
\begin{aligned}
  r_{k+s}&=u-sc &&(0\le s\le k),\qquad\text{in particular } A=u-kc,\\
  r_{2k+s}&=A-scu+\tbinom s2c^2 &&(0\le s\le k+1),\\
  r_{4k}&=r_{3k}-kcA+\tbinom k2c^2u-\tbinom k3c^3 .
\end{aligned}
\end{equation}
The first line follows from \eqref{eq:two}, because $r_0=\dots=r_{k-1}=1$. For the second line we add up
$r_{2k+i+1}-r_{2k+i}=-c\,r_{k+i}=-c(u-ic)$ for $0\le i<s$, and for the third line we add up
$r_{3k+i+1}-r_{3k+i}=-c\,r_{2k+i}$ for $0\le i<k$. Here $\sum_{i<s}i=\tbinom s2$ and $\sum_{i<k}\tbinom i2=\tbinom k3$.

\section{The orders (2.35) to (2.39)}\label{sec:all}

In this section we prove Theorem~\ref{thm:all}.

\subsection{Only the corner matters}

\begin{lemma}\label{lem:corner}
Let $1\le s\le k$ and $1\le j\le k$.
\begin{enumerate}
\item[(a)] $D_k(k+s,k+j)\ge\frac{sj}{k^2}\,D_k(2k,2k)$.
\item[(b)] If $D_k(2k,2k)>0$ and $D_{2k}(3k,3k)>0$, then $D_{2k}(2k+s,2k+j)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We call a finite sequence concave if its differences do not increase.

(a) We fix $j$. For $0\le s<k$ we have $r_s=1$, and \eqref{eq:Ddiff} gives
\[
  D_k(k+s+1,k+j)-D_k(k+s,k+j)=-c\,D_k(s,k+j)=-c\,(r_{k+j}-r_kr_{s+j}).
\]
Since $r_{s+j}$ does not increase with $s$, these differences do not increase. So $D_k(k+s,k+j)$ is concave in $s$ for
$0\le s\le k$. It is $0$ for $s=0$, and hence $D_k(k+s,k+j)\ge\frac sk\,D_k(2k,k+j)$. By symmetry the same inequality gives
$D_k(2k,k+j)=D_k(k+j,2k)\ge\frac jk\,D_k(2k,2k)$.

(b) We fix $j$ again and put $S(s)=D_{2k}(2k+s,2k+j)$ and $P(s)=D_{2k}(k+s,2k+j)$ for $0\le s\le k$. By \eqref{eq:Ddiff}
we have, for $0\le s<k$,
\[
  S(s+1)-S(s)=-c\,P(s),\qquad P(s+1)-P(s)=-c\,D_{2k}(s,2k+j)=-c\,(r_{2k+j}-r_{2k}r_{s+j}).
\]
As in (a), the sequence $P$ is concave. Moreover $P(k)=0$, and
$P(0)=r_kr_{2k+j}-r_{2k}r_{k+j}=-D_k(2k,k+j)<0$ by (a). If $P(s')\ge0$ for some $s'$, then $P(s)\ge0$ for $s'\le s\le k$,
because $P$ is concave and $P(k)=0$. So $P$ is negative at first and nonnegative from some place on. Hence $S$ is strictly
increasing at first, from $S(0)=0$ to $S(1)>0$ and possibly further, and from that place on it does not increase any more.
This shows that $S(s)\ge\min(S(1),S(k))$ for $1\le s\le k$. So $D_{2k}(2k+s,2k+j)>0$ if $D_{2k}(3k,2k+j)>0$. By symmetry we can use
this statement with $j$ in the place of $s$ and $k$ in the place of $j$, and it says that $D_{2k}(3k,2k+j)>0$ if
$D_{2k}(3k,3k)>0$.
\end{proof}

\subsection{The two corners}

Let $B_n=\binom{k+n-1}n$. For $0<p<1$ we have
\begin{equation}\label{eq:B}
  \frac1v=(1-p)^{-k}=\sum_{n\ge0}B_np^n,\qquad B_0=1,\quad B_1=k,\quad B_n=\Bigl(1+\frac{k-1}n\Bigr)B_{n-1}.
\end{equation}

\begin{lemma}\label{lem:series}
For $k\ge2$ and $0<p<1$
\begin{align*}
  D_k(2k,2k)=r_{2k}^2-r_kr_{3k}&=\frac{k(k-1)}2\,cv^2\sum_{n\ge3}\frac{n-2}n\,B_{n-1}\,p^n>0,\\
  D_{2k}(3k,3k)=r_{3k}^2-r_{2k}r_{4k}&=\frac{(k-1)k(k+1)}6\,c^2v^2\sum_{n\ge4}\frac{n-3}n\,B_{n-1}\,p^n>0 .
\end{align*}
\end{lemma}

\begin{proof}
We use \eqref{eq:values}. In the first case $A^2-uA=-kcA=-kcu+k^2c^2$ gives
\begin{align*}
  D_k(2k,2k)&=A^2-u\bigl(A-kcu+\tbinom k2c^2\bigr)=-kcu(1-u)+k^2c^2-\tbinom k2c^2u\\
  &=kcv\bigl(kp-u-\tfrac12(k-1)pu\bigr).
\end{align*}
We divide the last bracket by $v$ and get $kp/v-\bigl(1+\frac12(k-1)p\bigr)(1/v-1)$. In the power series of this function
the constant term is $0$, the coefficient of $p$ is $k-B_1=0$, and for $n\ge2$ the coefficient of $p^n$ is
$kB_{n-1}-B_n-\frac12(k-1)B_{n-1}=\frac{k-1}2\cdot\frac{n-2}nB_{n-1}$.

In the second case let $L=A-r_{3k}=kcu-\tbinom k2c^2=kc\bigl(u-\frac12(k-1)c\bigr)$. Then
\begin{align*}
  D_{2k}(3k,3k)&=(A-L)^2-A\bigl(A-L-kcA+\tbinom k2c^2u-\tbinom k3c^3\bigr)\\
  &=L^2+A\bigl(-L+kc(u-kc)-\tbinom k2c^2u+\tbinom k3c^3\bigr)
  =L^2-k^2c^2A+c^2vA\bigl(\tbinom k2+\tbinom k3p\bigr).
\end{align*}
Since $u^2-A=u^2-u+kc=v(kp-u)$, we have
$L^2-k^2c^2A=k^2c^2v\bigl(kp-u-(k-1)pu+\frac14(k-1)^2p^2v\bigr)$. So $D_{2k}(3k,3k)=c^2v^2\sum_ne_np^n$, where $e_n$ is the
coefficient of $p^n$ in
\[
  k^2\Bigl(\frac{kp}v-\bigl(1+(k-1)p\bigr)\frac uv+\frac{(k-1)^2}4\,p^2\Bigr)+\frac Av\Bigl(\tbinom k2+\tbinom k3p\Bigr).
\]
By \eqref{eq:B}, $u/v=1/v-1=\sum_{n\ge1}B_np^n$ and $A/v=1/v-1-kp=\sum_{n\ge2}B_np^n$. Hence $e_0=0$ and
$e_1=k^2(k-B_1)=0$. With $B_2=\frac12k(k+1)$ we get
\[
  e_2=k^2\bigl(k^2-B_2-(k-1)k+\tfrac14(k-1)^2\bigr)+\tbinom k2B_2=\tfrac14k^2(k-1)\bigl(-2k+(k-1)+(k+1)\bigr)=0,
\]
and for $n\ge3$, with $B_n-B_{n-1}=\frac{k-1}nB_{n-1}$,
\begin{align*}
  e_n&=k^2\bigl(kB_{n-1}-B_n-(k-1)B_{n-1}\bigr)+\tbinom k2B_n+\tbinom k3B_{n-1}\\
  &=k(k-1)\Bigl(-\frac kn+\frac12+\frac{k-1}{2n}+\frac{k-2}6\Bigr)B_{n-1}=\frac{(k-1)k(k+1)}6\cdot\frac{n-3}n\,B_{n-1}. \qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
(a) By Lemmas~\ref{lem:series} and~\ref{lem:corner}(a), $D_k(a,b)>0$ for $k<a,b\le2k$. So Lemma~\ref{lem:window} with $K=k$
gives (a).

(b) By Lemmas~\ref{lem:series} and~\ref{lem:corner}(b), $D_{2k}(a,b)>0$ for $2k<a,b\le3k$. So Lemma~\ref{lem:window} with
$K=2k$ gives (b).

(c) Let $n\ge6k+3$. Lemma~\ref{lem:products}(b) with $i=3k+1$ gives
\[
  I_n(3k+2)-I_n(3k+1)=c\,\bigl(I_{n-k-1}(3k+1)-I_{n-k-1}(2k+1)\bigr).
\]
This is positive by (b), because $2k+1<3k+1<(n-k-1)-2k$.
\end{proof}

So, for given $k$ and $p$, part (a) follows from its single case $I_{4k+1}(2k+1)>I_{4k+1}(k+1)$, and then part (b) from
$I_{6k+1}(3k+1)>I_{6k+1}(2k+1)$. We know of no such reduction for (2.34) with $t\ge3$, because then the sequences in the
proof of Lemma~\ref{lem:corner} can change their direction more often.

\section{The orders (2.32) and (2.33)}\label{sec:half}

\begin{proof}[Proof of Theorem~\ref{thm:half}(a)]
Let $H(b)=r_{2k-2}r_{b+2}-r_{2k}r_b$. By Lemma~\ref{lem:products}(a), $H(n-2k-1)=q\,(I_n(2k-1)-I_n(2k+1))$. The function
$H$ satisfies \eqref{eq:first} for $b\ge k$. So $H(b)>0$ for all $b\ge2k$ if and only if $H(2k+s)>0$ for $0\le s\le k-1$,
and if these $k$ values are negative, then $H(b)<0$ for all $b\ge2k$.

By \eqref{eq:values} and \eqref{eq:two} we have $r_{2k-2}=A+2c$ and
$r_{2k+s+2}-r_{2k+s}=-c(r_{k+s}+r_{k+s+1})=-c\bigl(2u-(2s+1)c\bigr)$. With
$r_{2k+s+2}=A-(s+2)cu+\frac12(s+2)(s+1)c^2$, $c=pv$, $u=1-v$ and $A=1-v-kpv$ we get
\begin{align*}
  H(2k+s)&=2c\,r_{2k+s+2}-cA\bigl(2u-(2s+1)c\bigr)\\
  &=cv\Bigl(\bigl(2+(2s+1)p\bigr)(1-v-kpv)-2(s+2)p(1-v)+(s+1)(s+2)p^2v\Bigr)\\
  &=cv\,\bigl(2-3p-v\,Q_s\bigr)
\end{align*}
with $Q_s=2+(2k-3)p+\gamma_sp^2$ and $\gamma_s=(2s+1)k-(s+1)(s+2)=-s^2+(2k-3)s+k-2$. As a function of $s$, $\gamma_s$ is
concave and symmetric about $s=k-\frac32$. So its largest value for the integers
$0\le s\le k-1$ is $\gamma_{k-1}=\gamma_{k-2}=k(k-2)$, and its smallest value is $\gamma_0=k-2>0$. So $Q_s>0$. If
$p\ge\frac23$, then $2-3p\le0$ and all $H(2k+s)$ are negative. In general, $H(2k+s)>0$ for all these $s$ if and only if
\begin{equation}\label{eq:pk}
  \frac{2-3p}{(1-p)^k}>2+(2k-3)p+k(k-2)p^2 .
\end{equation}
By \eqref{eq:B} the coefficient of $p^n$ in the power series of the left side is $2$ for $n=0$, and for $n\ge1$ it is
$2B_n-3B_{n-1}=\frac{2k-2-n}nB_{n-1}$, that is, $2k-3$ for $n=1$ and $k(k-2)$ for $n=2$. So \eqref{eq:pk} says that
\[
  g(p)=\sum_{n\ge3}\frac{2k-2-n}n\,B_{n-1}\,p^n>0 .
\]
The coefficients are positive for $3\le n<2k-2$, zero for $n=2k-2$ and negative for $n>2k-2$. Hence $p^{-(2k-2)}g(p)$ is
strictly decreasing in $p$. It is positive for small $p$, because $3<2k-2$, and negative for $p=\frac23$, because then
the left side of \eqref{eq:pk} is $0$. So $g$ has exactly one zero $p_k$ between $0$ and $1$, it lies below $\frac23$, and
\eqref{eq:pk} holds if and only if $p<p_k$.

For $p=\frac12$ condition \eqref{eq:pk} is $2^{k+1}>k^2+2k+2$. This is false for $k=3$, where it reads $16>17$. It is true
for $k=4$, and hence for all $k\ge4$, because $2(k^2+2k+2)>(k+1)^2+2(k+1)+2$ for $k\ge2$. So $p_3<\frac12$ and
$p_k>\frac12$ for $k\ge4$. Finally, for every fixed positive $p<\frac23$ the left side of \eqref{eq:pk} grows
exponentially with $k$ and the right side only like $k^2$. So $p_k\to\frac23$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:half}(b)]
Let $\frac12\le p<1$, $2k<i<3k-1$ and $n\ge2i+1$. We write $i=2k+1+l$ with $0\le l\le k-3$, and $m=n-i-k-1$. Then
$m\ge i-k=k+l+1$. By Lemma~\ref{lem:products} the sign of $I_n(i+1)-I_n(i)$ is the sign of
$I_{n-k-1}(i)-I_{n-k-1}(i-k)$ and hence of
\[
  G(m)=r_{2k+l}\,r_m-r_{k+l}\,r_{m+k}.
\]
The function $G$ satisfies \eqref{eq:first} for $m\ge k$, and $G(k+l)=0$. So we only have to show that $G(m)>0$ for
$k+l<m<2k+l$.

For $0\le j\le k$ we get from \eqref{eq:values}
\begin{equation}\label{eq:G}
\begin{aligned}
  G(k+j)&=\bigl(A-lcu+\tbinom l2c^2\bigr)(u-jc)-(u-lc)\bigl(A-jcu+\tbinom j2c^2\bigr)\\
  &=(j-l)c(u^2-A)-\Bigl(\tbinom j2-\tbinom l2\Bigr)c^2u+\Bigl(l\tbinom j2-j\tbinom l2\Bigr)c^3\\
  &=(j-l)cv\Bigl(kp-u\bigl(1+\tfrac12p(j+l-1)\bigr)+\tfrac12p^2v\,lj\Bigr),
\end{aligned}
\end{equation}
because $u^2-A=v(kp-u)$, $\tbinom j2-\tbinom l2=\frac12(j-l)(j+l-1)$ and $l\tbinom j2-j\tbinom l2=\frac12lj(j-l)$. Since
$j+l-1\le2k-4$, the big bracket is at least $kp-u\bigl(1+p(k-2)\bigr)=kpv+u(2p-1)>0$. So $G(k+j)$ has the sign of $j-l$. In
particular, $G(m)>0$ for $k+l<m\le2k$. For $m\ge k$ equation \eqref{eq:two} gives $G(m+1)-G(m)=-c\,G(m-k)$. Hence
$G(2k+j+1)-G(2k+j)=-c\,G(k+j)>0$ for $0\le j<l$, and $G(m)$ keeps growing from $G(2k)>0$ up to $m=2k+l$.
\end{proof}

The number $\frac12$ in Theorem~\ref{thm:half}(b) cannot be replaced by a smaller one. For $l=k-3$ and $j=k$, which means
$i=3k-2$ and $n=6k-1$, the big bracket in \eqref{eq:G} is $kpv+u(2p-1)+\frac12p^2v\,k(k-3)$. If $p<\frac12$ is fixed and $k$
grows, it tends to $2p-1<0$, because $v=(1-p)^k$ decreases exponentially. So $I_{6k-1}(3k-1)<I_{6k-1}(3k-2)$ for all
sufficiently large $k$.

\section{The order (2.34)}\label{sec:t}

\subsection{The smallest counterexample}\label{sec:smallest}

Let $k=3$ and $p=\frac12$. Then $N_{30}=98950096$, $N_{32}=334745777$, $N_{34}=1132436852$ and
\[
  N_{32}^2=112054735219333729\;<\;112054735219337792=N_{30}N_{34} .
\]
In the system with $n=65$ components these products belong to the components $33$ and $31=10k+1$. So
$I_{65}(33)<I_{65}(31)$. With $N_{65}=181195222170528322$ we get the values in \eqref{eq:counter}.

By Theorem~\ref{thm:t}(a), which we prove in Section~\ref{sec:true}, a failure of (2.34) needs $t\ge9$. Since component
$tk+2$ has to belong to the first half, it also needs $n\ge2(tk+2)-1$, and this is at least $75$ for $k\ge4$ and at least
$69$ for $k=3$ and $t\ge11$. So for $n\le65$ only $k=3$ and $t=9$ or $t=10$ are possible, and by Lemma~\ref{lem:window}
three pairs $(a,b)$ decide in each case. For $K=27$ and $(a,b)=(28,28),(28,29),(29,29)$ the values of
$N_aN_b-N_KN_{a+b-K}$ are $5345$, $5264$, $2209$. So the order holds for $t=9$ and all $n$. For $K=30$ and
$(a,b)=(31,31),(31,32),(32,32)$ they are $10609$, $7473$, $-4063$, and these pairs belong to $n=63,64,65$. So $n=65$ is
the smallest possible value. If one does not count the middle component of a system with odd $n$ to the first half, as the
condition $n\ge2i$ in \cite[p.~10]{Yao} suggests, then the smallest failure is $n=72$, with $k=3$, $t=11$ and the
components $36$ and $34$.

Table~\ref{tab:first} shows the first failure for other $k$, found in the same way with exact integers. Its last column
will be explained in the next section.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrrc@{\qquad\qquad}rrrrrc}
\toprule
$k$ & $t$ & $n$ & $i$ & $tk+1$ & period & $k$ & $t$ & $n$ & $i$ & $tk+1$ & period\\
\midrule
3 & 10 & 65 & 33 & 31 & 2.887 & 12 & 12 & 297 & 149 & 145 & 11.252\\
4 & 9 & 77 & 39 & 37 & 3.775 & 13 & 13 & 346 & 173 & 170 & 12.222\\
5 & 9 & 95 & 48 & 46 & 4.673 & 14 & 14 & 399 & 200 & 197 & 13.196\\
6 & 9 & 114 & 57 & 55 & 5.582 & 15 & 15 & 457 & 228 & 226 & 14.175\\
7 & 9 & 133 & 67 & 64 & 6.503 & 16 & 15 & 495 & 248 & 241 & 15.156\\
8 & 10 & 166 & 83 & 81 & 7.436 & 17 & 16 & 556 & 278 & 273 & 16.140\\
9 & 10 & 188 & 94 & 91 & 8.378 & 18 & 17 & 623 & 311 & 307 & 17.126\\
10 & 11 & 227 & 113 & 111 & 9.329 & 19 & 18 & 694 & 347 & 343 & 18.114\\
11 & 11 & 255 & 128 & 122 & 10.287 & 20 & 19 & 769 & 385 & 381 & 19.104\\
\bottomrule
\end{tabular}
\caption{The smallest $n$ for which the order (2.34) fails for given $k$ and $p=\frac12$, with $I_n(i)<I_n(tk+1)$. The
number $t$ is also the smallest one for which there is a failure.}\label{tab:first}
\end{table}

\subsection{The other zeros of the characteristic polynomial}\label{sec:zeros}

The recurrence \eqref{eq:first} has the characteristic polynomial
\[
  f(z)=z^k-p\,(z^{k-1}+qz^{k-2}+\dots+q^{k-1}),\qquad(z-q)f(z)=z^{k+1}-z^k+c .
\]
So every zero $z$ of $f$ satisfies
\begin{equation}\label{eq:zero}
  z^k(1-z)=c .
\end{equation}

\begin{lemma}\label{lem:zeros}
Let $k\ge3$ and $0<p<1$.
\begin{enumerate}
\item[(a)] $f$ has exactly one positive zero $x$. All zeros of $f$ are simple, and $|z|<x$ for all zeros $z\ne x$.
\item[(b)] Among the zeros $z\ne x$ exactly two have the largest modulus. They are not real and conjugate to each other.
Let $z_1$ be the one with positive imaginary part. Then $z_1^k$ has an argument $\psi$ with $0<\psi<\pi$.
\item[(c)] There are numbers $C_z\ne0$ such that $r_m=\sum_zC_zz^m$ for all $m\ge0$, where $z$ runs through the zeros of
$f$. The number $C=C_x$ is positive.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The equation $f(z)=0$ means $1=\sum_{i=1}^kpq^{i-1}z^{-i}$. For $z>0$ the right side is strictly decreasing, with
negative derivative, from $\infty$ to $0$. So there is exactly one positive zero, and it is simple. For any other zero $z$
we have $1\le\sum_ipq^{i-1}|z|^{-i}$, so $|z|\le x$, and equality holds only if all terms $z^{-i}$ are positive, that is,
for $z=x$. A multiple zero of $f$ would be a zero of the derivative $z^{k-1}((k+1)z-k)$ of $z^{k+1}-z^k+c$. This derivative
has only the zeros $0$ and $k/(k+1)$, but $f(0)\ne0$, and the positive zero of $f$ is simple.

(b) By \eqref{eq:zero}, $|z|^k|1-z|=c$. So two zeros with the same modulus have the same distance from $1$, and they are
equal or conjugate. If $z$ is a negative zero, then $|z|^k(1+|z|)=c$, and for a zero $z'$ that is not real we have
$|z'|^k(1+|z'|)>|z'|^k|1-z'|=c$. Hence $|z'|>|z|$. It also follows that there is at most one negative zero, and there is
none if $k$ is odd, because then $z^k(1-z)<0$ for $z<0$. So for every $k\ge3$ there are zeros that are not real, and the
largest modulus among the zeros $z\ne x$ belongs to a pair of them. Finally, $1-z_1$ has a negative imaginary part, so
$z_1^k=c/(1-z_1)$ has a positive one.

(c) Since the zeros are simple, $r_m=\sum_zC_zz^m$ with some numbers $C_z$. Suppose that $C_{z_0}=0$ for a zero $z_0$. Then
the sequence $r_0,r_1,\dots$ satisfies the recurrence of order $k-1$ with the characteristic polynomial
$h(z)=f(z)/(z-z_0)$. For the first $k$ terms $r_0=\dots=r_{k-1}=1$ this gives $h(1)=0$. But
$f(1)=1-p(1+q+\dots+q^{k-1})=q^k\ne0$. So all $C_z\ne0$. By (a), $r_mx^{-m}\to C$, and since $r_m>0$, we get $C>0$.
\end{proof}

Let $e_m=r_m/(Cx^m)-1$ be the relative deviation of $r_m$ from its main term. By the lemma $e_m\to0$, and
\begin{equation}\label{eq:wave}
  \Bigl(\frac x{|z_1|}\Bigr)^me_m=R\cos(m\theta+\alpha)+o(1)\qquad(m\to\infty),
\end{equation}
where $\theta$ is the argument of $z_1$ with $0<\theta<\pi$, $R=2|C_{z_1}|/C>0$, and $\alpha$ is the argument of
$C_{z_1}$.

\begin{lemma}\label{lem:fail}
Let $t\ge1$ and $e_{tk}>0$. Then for all sufficiently large $n$ there is an $i$ with $tk+1<i\le(n+1)/2$ and
$I_n(i)<I_n(tk+1)$.
\end{lemma}

\begin{proof}
Since $e_m\to0$, there is an $m>tk$ with $e_m<e_{tk}$. For $n\to\infty$ the products $r_mr_{n-1-m}$ and
$r_{tk}r_{n-1-tk}$, divided by $C^2x^{n-1}$, tend to $1+e_m$ and $1+e_{tk}$. So $r_mr_{n-1-m}<r_{tk}r_{n-1-tk}$ for all
large $n$, which means that $I_n(m+1)<I_n(tk+1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:t}(c)]
For $m=tk$ the angle in \eqref{eq:wave} is $tk\theta+\alpha$. If $t$ grows by $1$, it grows by $k\theta$, and up to
multiples of $2\pi$ this is the argument $\psi$ of $z_1^k$, with $0<\psi<\pi$. We choose $\eta>0$ so small that the angles
with cosine larger than $\eta$ form an arc of length greater than $\psi$. The angles for $t=1,2,3,\dots$ go round in steps
of length $\psi$, so they cannot jump over this arc, and they meet it infinitely often. For all large $t$ among these,
\eqref{eq:wave} gives $e_{tk}>0$, and Lemma~\ref{lem:fail} applies.
\end{proof}

The wave \eqref{eq:wave} explains Table~\ref{tab:first}. Its period $2\pi/\theta$, in the last column of the table, is a
little less than $k$. For $k=3$ and $p=\frac12$ there is only one pair of zeros besides $x=0.9196$, so \eqref{eq:wave} holds
without the error term, with $\theta=124.69$ degrees. With every block of three components the wave moves on by a full turn
and $\psi=3\theta-360=14.07$ degrees more. Figure~\ref{fig:wave} shows the values for $m=3t$. At first they are near the
lowest point of the wave. After about ten blocks they come close to $0$. Then other components have smaller values, and the
order fails, until the wave is near its lowest point again.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.33cm,y=5.2cm]
  \draw[->] (0,0) -- (42.5,0) node[right] {$t$};
  \draw[->] (0,-0.28) -- (0,0.31);
  \draw (0.2,0.25) -- (-0.2,0.25) node[left] {$0.25$};
  \draw (0.2,-0.25) -- (-0.2,-0.25) node[left] {$-0.25$};
  \foreach \t in {10,20,30,40} \draw (\t,0.014) -- (\t,-0.014) node[below] {$\t$};
  \draw[gray] plot[domain=0:41,samples=124] (\x,{0.248545*cos(14.067*\x+119.0909)});
  \foreach \t in {1,2,3,4,5,6,7,8,9,26,27,28,29,30,31,32,33,34,35}
    \fill (\t,{0.248545*cos(14.067*\t+119.0909)}) circle (1.9pt);
  \foreach \t in {10,11,12,13,14,15,16,17,18,19,20,21,22,23,24,25,36,37,38,39,40}
    \draw[fill=white] (\t,{0.248545*cos(14.067*\t+119.0909)}) circle (1.9pt);
\end{tikzpicture}
\caption{The numbers $(x/|z_1|)^{3t}e_{3t}$ for $k=3$ and $p=\frac12$. Full dots: the order (2.34) holds for this $t$ and
all $n$. Open dots: it fails for some $n$.}\label{fig:wave}
\end{figure}

The wave also gives the average length of the \emph{segments} of Zhu, Yao and Kuo, the parts between neighboring local
minima of the importance, for which no formula was known \cite[Section~2.2.2]{Yao}. For large $n$ the importances of the
first components have the same order as the numbers $e_{i-1}$. By \eqref{eq:wave} these have one local minimum per period,
because $e_{m+1}-e_m$ is a wave with the same angle $\theta<\pi$. So the average length is $2\pi/\theta$ in the limit. For
$k=8$ and $p=0.2$ this is $7.16$, and in the example with $n=128$ in \cite[Figure~2.4]{Yao} the segments have the lengths
$8,8,8,7,7,7,7,8$ up to the middle of the system.

\subsection{An exact formula for the deviation}\label{sec:formula}

From now on $p=\frac12$, so that $c=2^{-k-1}$ and $v=2c$. For integers $j\ge1$ and $y\ge1$ let
\begin{equation}\label{eq:phi}
  \varphi_j(y)=\binom{y+j-1}j-2\binom{y+j-2}{j-1}=\frac{y-j-1}j\binom{y+j-2}{j-1},
\end{equation}
and let $\varphi_j(y)=0$ for $y\le0$. Then
\begin{equation}\label{eq:phiprop}
  |\varphi_j(y)|\le\binom{y+j-1}j\quad(y\ge1),\qquad\varphi_j(y)-\varphi_j(y-1)=\varphi_{j-1}(y)\quad(j\ge2,\ y\text{ any integer}).
\end{equation}
The first property holds because the second binomial coefficient in \eqref{eq:phi} is not larger than the first one, and
the second property follows from Pascal's rule and $\varphi_j(1)=-1$.

\begin{lemma}\label{lem:formula}
Let $p=\frac12$ and $k\ge3$. The series $\delta(m)=\sum_{j\ge1}c^j\varphi_j(jk-m)$ converges for every integer $m$, and
$r_m=Cx^m-\delta(m)$ for all $m\ge0$, with $x$ and $C$ from Lemma~\ref{lem:zeros}. In particular,
$e_m=-\delta(m)/(Cx^m)$.
\end{lemma}

\begin{proof}
On $[0,1]$ the function $y^k(1-y)$ grows up to $y=\frac k{k+1}$, where it is $k^k/(k+1)^{k+1}$, and then it decreases. It has
the value $c$ for $y=\frac12$ and for $y=x$. Here $x\ne\frac12$, because otherwise $\frac12$ would be a multiple zero of
$z^{k+1}-z^k+c$, and only $\frac k{k+1}$ can be one. So $\frac12<\frac k{k+1}<x$, we have $y^k(1-y)>c$ for $\frac12<y<x$, and
$\kappa:=c(k+1)^{k+1}/k^k<1$.

The binomial theorem gives $\binom Nj\le k^j(1+\frac1k)^N$. With $N=(k+1)j-m-1$ and \eqref{eq:phiprop} we get
$c^j|\varphi_j(jk-m)|\le\kappa^j\bigl(\frac k{k+1}\bigr)^{m+1}$. So the series converges, and for all integers $m$
\begin{equation}\label{eq:deltabound}
  |\delta(m)|\le\frac\kappa{1-\kappa}\Bigl(\frac k{k+1}\Bigr)^{m+1}.
\end{equation}

Let $F(m)=r_m+\delta(m)$ for $m\ge0$ and $F(m)=1+\delta(m)$ for $m<0$. We claim that
\begin{equation}\label{eq:F}
  F(m+1)-F(m)=-c\,F(m-k)\qquad\text{for all integers $m$.}
\end{equation}
By \eqref{eq:phiprop} we have
$\delta(m+1)-\delta(m)=-\sum_{j\ge1}c^j\bigl(\varphi_j(jk-m)-\varphi_j(jk-m-1)\bigr)=-c\,\delta(m-k)-c\,\mu$ with
$\mu=\varphi_1(k-m)-\varphi_1(k-m-1)$. Since $\varphi_1(y)=y-2$ for $y\ge1$, we have $\mu=0$ for $m\ge k$, $\mu=-1$ for
$m=k-1$ and $\mu=1$ for $m\le k-2$. In the first case \eqref{eq:F} follows from \eqref{eq:two}. In the second case it
follows from $r_k-r_{k-1}=-v=-2c$ and $F(-1)=1+\delta(-1)$. In the third case it follows from $r_m=1$ for $0\le m<k$ and
$F(m-k)=1+\delta(m-k)$.

So $F$ satisfies, for all integers $m$, the recurrence with the characteristic polynomial $z^{k+1}-z^k+c=(z-\frac12)f(z)$. Its
zeros are simple, and therefore $F(m)=\sum_za_zz^m$ with some numbers $a_z$. For a zero $z\ne x$ we have $|z|<x$ and
$|z|^k(1-|z|)\le|z|^k|1-z|=c$, and hence $|z|\le\frac12$. If some of these $a_z$ were not $0$, then $|F(m)|$ would, for a sequence
$m\to-\infty$, be at least a positive constant times $2^{|m|}$. But by \eqref{eq:deltabound} it is at most a constant
times $\bigl(\frac{k+1}k\bigr)^{|m|}$. So $F(m)=a_xx^m$. For $m\to\infty$ we have $\delta(m)x^{-m}\to0$ by \eqref{eq:deltabound},
because $\frac k{k+1}<x$. So $a_x=\lim r_mx^{-m}=C$.
\end{proof}

We also need an estimate for the terms of such series. Let $t\ge1$ and $T_h=c^{h-1}\binom{hk+t+h-1}{t+h}$ for $h\ge1$. Then
\begin{equation}\label{eq:ratio}
  \frac{T_{h+1}}{T_h}=c\,\frac{(h+1)k+t+h}{t+h+1}\prod_{i=0}^{t+h-1}\frac{(h+1)k+i}{hk+i}\le c(k+1)\Bigl(1+\frac1h\Bigr)^{t+h}.
\end{equation}
The right side of \eqref{eq:ratio} decreases when $h$ grows, because the derivative of $(t+h)\log(1+\frac1h)$ is
$\log(1+\frac1h)-\frac{t+h}{h(h+1)}\le\log(1+\frac1h)-\frac1h<0$.

\subsection{The true orders}\label{sec:true}

\begin{proof}[Proof of Theorem~\ref{thm:t}(a)]
The case $t=2$ is Theorem~\ref{thm:all}(b). Let $3\le t\le8$ and $K=tk$. By Lemma~\ref{lem:window} it is enough to show
that $D_K(a,b)>0$ for $K<a\le b<K+k$. For $3\le k\le19$ these are $6\sum_{k=3}^{19}\binom k2=6834$ inequalities
$N_aN_b>N_KN_{a+b-K}$ between integers, and both programs of Section~\ref{sec:programs} check them. Let $k\ge20$.

Let $a=K+s$ and $b=K+j$ with $1\le s,j\le k-1$, and let $d=a+b-K$. We write $r_m=F(m)-\delta(m)$ with $F(m)=Cx^m$. Since
$F(a)F(b)=F(K)F(d)$,
\begin{equation}\label{eq:Dexact}
  D_K(a,b)=F(K)\,\delta(d)+F(d)\,\delta(K)-F(a)\,\delta(b)-F(b)\,\delta(a)+\delta(a)\,\delta(b)-\delta(K)\,\delta(d).
\end{equation}
Only arguments $K+y$ with $0\le y\le2k-2$ occur. In $\delta(K+y)$ the terms with $j\le t$ vanish, the term with $j=t+1$ is
$c^{t+1}\varphi_{t+1}(k-y)$, and by \eqref{eq:phiprop} the rest is at most $c^{t+1}(T_2+T_3+\dots)$ in absolute value. In
\eqref{eq:ratio} we have $c(k+1)\le21\cdot2^{-21}$ and $(1+\frac1h)^{t+h}\le(\frac32)^{10}<58$ for $h\ge2$. So
\begin{gather*}
  \delta(K+y)=c^{t+1}\bigl(\varphi_{t+1}(k-y)+\rho_y\bigr),\qquad|\rho_y|\le Z:=1.001\,c\binom{2k+t+1}{t+2},\\
  |\delta(K+y)|\le c^{t+1}W,\qquad W:=\binom{k+t}{t+1}+Z .
\end{gather*}
The probability $1-r_m$ that $k$ consecutive ones of $m$ components fail is at most $(m-k+1)2^{-k}$. So
$|1-F(K+y)|\le(1-r_{K+y})+|\delta(K+y)|\le2c(t+1)k+c^{t+1}W$. We insert all this in \eqref{eq:Dexact} and obtain
\begin{equation}\label{eq:main}
  \frac{D_K(a,b)}{c^{t+1}}\ge M-4Z-8c(t+1)kW-6c^{t+1}W^2
\end{equation}
with $M=\varphi_{t+1}(k)+\varphi_{t+1}(k-s-j)-\varphi_{t+1}(k-s)-\varphi_{t+1}(k-j)$. Next we show that
\begin{equation}\label{eq:M}
  M\ge\varphi_{t-1}(k)-(t-1)\,\frac1t\binom{2t-2}{t-1}.
\end{equation}
By \eqref{eq:phiprop} we have $M=\sum_{i=0}^{s-1}\bigl(\varphi_t(k-i)-\varphi_t(k-j-i)\bigr)$. By \eqref{eq:phi} the
differences $\varphi_t(y)-\varphi_t(y-1)=\varphi_{t-1}(y)$ are negative for $1\le y<t$, zero for $y=t$ and positive for
$y>t$, and $\varphi_t(0)=\varphi_t(t+1)=0$. So the smallest value of $\varphi_t$ is
$\varphi_t(t)=-\frac1t\binom{2t-2}{t-1}$, we have $\varphi_t(y)\le0$ for $y\le t+1$, and for $y\ge t+1$ the number
$\varphi_t(y)$ is the largest one of all $\varphi_t(y')$ with $y'\le y$. Hence the summand for $i=0$ is at least
$\varphi_t(k)-\varphi_t(k-1)=\varphi_{t-1}(k)$. The other summands are nonnegative if $k-i\ge t+1$. If $k-i\le t$, then
$\varphi_t(k-j-i)\le0$ and the summand is at least $\varphi_t(t)$. This happens at most $t-1$ times, because
$k-i\ge k-s+1\ge2$. This proves \eqref{eq:M}.

For $k=20$ and $t=3,4,\dots,8$ the main term $\varphi_{t-1}(k)$ in \eqref{eq:M} is $170$, $1120$, $5775$, $24794$, $92092$,
$303600$, and everything that is subtracted in \eqref{eq:M} and \eqref{eq:main} adds up to less than $9$, $47$, $240$,
$1162$, $5350$, $23439$. So $D_K(a,b)>0$. If $k$ grows, the main term grows too, because
$\varphi_{t-1}(k)-\varphi_{t-1}(k-1)=\varphi_{t-2}(k)>0$. The terms that are subtracted in \eqref{eq:main} decrease: if we
replace $k\ge20$ by $k+1$, then $Z$ is multiplied by
\[
  \frac12\cdot\frac{(2k+t+3)(2k+t+2)}{(2k+1)\,2k}\le\frac12\cdot\frac{51\cdot50}{41\cdot40}<1,
\]
$ck\binom{k+t}{t+1}$ is multiplied by
$\frac12\cdot\frac{k+1}k\cdot\frac{k+t+1}k\le\frac12\cdot\frac{21}{20}\cdot\frac{29}{20}<1$, and $c$ and $ck$ decrease too.
Hence $D_K(a,b)>0$ for all $k\ge20$.
\end{proof}

\subsection{The false orders}\label{sec:false}

\begin{proof}[Proof of Theorem~\ref{thm:t}(b)]
For $t=9,10,\dots,18$ Table~\ref{tab:first} contains examples, with $k=4,3,10,12,13,14,15,17,18,19$. The statement about
$n=65$ was proved in Section~\ref{sec:smallest}. For $t\ge19$ we take $k=t$ and show that $\delta(k^2)<0$. Then $e_{tk}>0$
by Lemma~\ref{lem:formula}, and Lemma~\ref{lem:fail} gives what we want.

By definition $\delta(k^2)=c^{k+1}\sum_{h\ge1}c^{h-1}\varphi_{k+h}(hk)$. The first two terms of the sum are
\[
  \varphi_{k+1}(k)=-\frac2{k+1}\binom{2k-1}k=-\frac1{k+1}\binom{2k}k,\qquad
  c\,\varphi_{k+2}(2k)=\frac{k-3}{k+2}\,c\binom{3k}{k+1}<c\binom{3k}{k+1}.
\]
For $h\ge3$ we use $|c^{h-1}\varphi_{k+h}(hk)|\le T_h$ and \eqref{eq:ratio}, both with $t=k$. Here
$T_2=c\binom{3k+1}{k+2}=\frac{3k+1}{k+2}\,c\binom{3k}{k+1}<3c\binom{3k}{k+1}$. For $k=19$ the bound in \eqref{eq:ratio} is
less than $0.096$ if $h=2$ and less than $0.011$ if $h\ge3$. For larger $k$ these bounds are smaller, because they are
multiplied by at most $\frac34\cdot\frac{k+2}{k+1}<1$ if $k$ grows by $1$. So the terms with $h\ge3$ add up to less than
$3\cdot0.096/(1-0.011)<0.3$ times $c\binom{3k}{k+1}$. Together
\[
  \frac{\delta(k^2)}{c^{k+1}}<-\frac1{k+1}\binom{2k}k\,\bigl(1-1.3\,U_k\bigr),\qquad
  U_k=c\,(k+1)\binom{3k}{k+1}\Big/\binom{2k}k .
\]
We have $U_{19}<0.66$, and
\[
  \frac{U_{k+1}}{U_k}=\frac{(3k+1)(3k+2)(3k+3)}{8k(2k+1)^2}<1\qquad(k\ge6),
\]
because $8k(2k+1)^2-(3k+1)(3k+2)(3k+3)=5k^3-22k^2-25k-6>0$ for $k\ge6$. So $1.3\,U_k<1$ and $\delta(k^2)<0$ for all
$k\ge19$.
\end{proof}

\section{Programs}\label{sec:programs}

Two programs accompany the paper as ancillary files. They are written in Python, need no other packages, share no code and
run for less than a minute each.

The program \file{verify.py} computes importances from the definition, by a walk along the row that keeps track of the
current run of failed components. So it tests Theorems~\ref{thm:all} and~\ref{thm:half} for small systems and shows that
(2.34) fails only once for $n\le65$. Then it checks the $6834$ inequalities, Table~\ref{tab:first} and the numbers in
Sections~\ref{sec:smallest}, \ref{sec:true} and~\ref{sec:false}. The program \file{second\_check.py} counts the states of
the system by the number of failed components, which proves the orders of Theorem~\ref{thm:all} for small systems and all
$p$ at once. It checks the $6834$ inequalities again, Table~\ref{tab:first} without Lemma~\ref{lem:window} by going through
all $n$, the formulas, lemmas and estimates of Sections~\ref{sec:products} to~\ref{sec:t} at many values, and what is said
about small $k$ in the next section.

\section{Open questions}

\subsection*{All failures of (2.34)} For which pairs $(k,t)$ does the order (2.34) hold for $p=\frac12$ and all $n$? By
Lemma~\ref{lem:window} each pair is decided by $k(k-1)/2$ inequalities between integers. For $16\le k\le40$ the smallest $t$
with a failure is $t=k-1$. Is this so for all $k\ge16$?

\subsection*{Other values of p} For $p=\frac1{40},\frac2{40},\dots,\frac{39}{40}$ and $3\le k\le14$ the order (2.34) with
$t=3$ holds for all $n$, and if $p\ge\frac12$, all orders with $t\le8$ hold. For $t=4$, $k=12$ and $p=\frac1{40}$ the order
fails: $I_{113}(57)<I_{113}(49)$. Is the order with $t=3$ true for all $k$ and $p$? This would contain
Theorem~\ref{thm:all}(c).

\subsection*{Numbers of failed components} Let $f_d(i)$ be the number of sets of $d$ components that contain component $i$
and whose failure brings the system down. If $f_d(i)\ge f_d(j)$ for all $d$, then $I_n(i)\ge I_n(j)$ for all $p$, see
\cite[Lemma~2.3]{CCuH}, where this comparison is ascribed to Hwang. Do the orders of Theorem~\ref{thm:all} hold in this
stronger sense? For $3\le k\le12$ they do, for all $n$. This is a finite check, because the recurrence \eqref{eq:Drec} has
positive coefficients also if $p$ and $q$ are independent variables.

\subsection*{Segments} Zhu, Yao and Kuo observed that no segment is longer than $k$ \cite[Section~2.2.2]{Yao}. This is
still open.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}